\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{pgfplots}
\usepgfplotslibrary{groupplots}
\pgfplotsset{compat=1.18}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb{R}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\diag}{\mathrm{diag}}
\newcommand{\To}{\rightsquigarrow}
\newcommand{\Sa}{(\mathrm{S}_1)}
\newcommand{\Sb}{(\mathrm{S}_2)}
\newcommand{\Sc}{(\mathrm{S}_3)}
\newcommand{\Pa}{(\mathrm{P}_1)}
\newcommand{\Pbb}{(\mathrm{P}_2)}

\title{Dispersal-induced growth in seasonal patches:\\ a sharp bound and the critical dispersal rate}
\author{Sebastian Senge\\Independent Researcher}
\date{}

\begin{document}
\emergencystretch=3em
\maketitle

\begin{abstract}
A population that lives in several patches can grow although every patch is a sink on average, if the seasons differ between patches and individuals disperse. We study the
growth rate $\Lambda(m,T)$ of linear patch models with piecewise constant seasons, dispersal rate $m$ and period $T$. The dispersal network may change with the season and need not be connected.

We prove that $\Lambda(m,T)$ is at most the largest average growth rate that a single line of descent can collect along the dispersal routes. The bound holds for all $m$ and $T$. For a cyclic system
of three patches from the literature it gives the conjectured bound $(a+b)/2$, which is optimal.

For long periods we determine the limit of $\Lambda$ for every dispersal network, with an error of order $(\log T)/T$. If individuals move in each season only from a set of patches to patches outside it, we also give the limit for fast dispersal, for every period.
This yields the limits conjectured for two further three-patch systems, where for one of them the conjectured formula holds exactly for $m\le a-b$ and we give the correct value for larger $m$.

We then describe the critical dispersal rate, at which $\Lambda$ changes sign, at the three ends of the critical curve. If every patch is a sink on average and the bound is positive, then for long periods the smallest dispersal rate that causes growth is $e^{-(\kappa^*+o(1))T}$, where $\kappa^*$ is the largest
growth per dispersal step over closed routes. Near a dispersal rate at which the long-period limit vanishes, the critical period grows like the inverse distance, with an explicit constant, if the dominant eigenvalues of the seasons are simple and a nondegeneracy condition holds. For fast dispersal, the critical curve of two one-way two-patch systems has, under explicit sign conditions, a branch
on which the period is asymptotic to $s^*/m$ with an explicit $s^*$. For two-patch examples, the behaviour at these three ends was stated as open in the literature.
\end{abstract}

\section{Introduction}

A sink is a habitat patch in which a population declines on average. Several sinks can sustain a population together if good conditions move between patches and individuals disperse. The effect is called dispersal-induced growth
\cite{katriel,blss}. In a linear model with periodic seasons, it means that the growth rate $\Lambda(m,T)$ is positive for some dispersal rate $m$ and period $T$ although it is negative without dispersal.

If the dispersal network is strongly connected in every season, the limits of $\Lambda$ for long periods and fast dispersal follow from the Perron vectors of the seasons \cite{blss}. If the network may be disconnected or one-way within a season, the
Perron eigenvalue of a season can lie in a part of the network that the population does not reach. This case was studied in \cite{bl}, with limits under stability hypotheses, and with conjectures and open problems for explicit systems of two and three patches. This paper answers several of them.

\begin{itemize}
\item \emph{A bound for all $m$ and $T$} (Theorem~\ref{thm:A}). $\Lambda(m,T)\le\mu(U)$, where $\mu(U)$ is the largest average rate along a closed route. For system $\Sa$ below this is the bound $(a+b)/2$ conjectured in \cite{bl}. The upper limit of $\Lambda$
for this system was stated as an open problem in \cite{blss}.
\item \emph{Long periods} (Theorem~\ref{thm:B}). $\Lambda(m,T)=\mu(V)+O((\log T)/T)$ for every network and every $m>0$, where $\mu(V)$ is the analogue of $\mu(U)$ with the growth rates of the strongly connected classes of each season.
\item \emph{Fast dispersal} (Theorem~\ref{thm:C}). The limit $m\to\infty$ for one-way dispersal out of a set of patches.
\item \emph{The critical curve.} Its asymptotics near the origin (Theorem~\ref{thm:D}), near the dispersal rate $m^*$ at which the long-period limit vanishes (Theorem~\ref{thm:E}) and for fast dispersal (Theorem~\ref{thm:F}).
\end{itemize}

\paragraph{Related work.} Dispersal-induced growth in two sinks was analysed in \cite{katriel}. It was shown in \cite{dyn} that, if a circuit has positive growth index, the smallest dispersal rate that causes growth is at most $e^{-\alpha T}$ for some $\alpha>0$ and all large $T$. Theorem~\ref{thm:D} adds the matching decay side and gives the exact exponent $\kappa^*$. The maximal
cycle mean of a matrix is its spectral radius in the max-plus algebra, and the asymptotics of Perron roots of matrices with exponentially large or small entries by max-plus methods are classical \cite{friedland,abg}. We use them in Lemma~\ref{lem:rho}, with a short proof.

\section{Model and notation}\label{sec:model}

There are $n$ patches and $K$ seasons with relative lengths $\sigma_k>0$, $\sum_k\sigma_k=1$. In season $k$, of length $\sigma_kT$, the densities follow
\[
x'=A_kx,\qquad A_k=R_k+mL_k,\qquad R_k=\diag(r_{k,1},\dots,r_{k,n}),
\]
where $r_{k,i}$ is the growth rate in patch $i$, $m>0$ is the dispersal rate, and $L_k$ has nonnegative entries off the diagonal and zero column sums. We index matrices as $M(j,i)$, to $j$ from $i$. The growth rate is
\[
\Lambda(m,T)=\frac1T\log\rho(\Phi(T)),\qquad\Phi(T)=e^{\sigma_KTA_K}\cdots e^{\sigma_1TA_1},
\]
with $\rho$ the spectral radius. The network of season $k$ has an edge $i\to j$ if $i\ne j$ and $L_k(j,i)>0$. We write $i\To j$ if $j$ can be reached from $i$, including $i\To i$. A \emph{class} is a strongly connected component.

\paragraph{The systems of \cite{bl}.} The three-patch systems have three seasons of equal length. In season $k$ patch $p_k$ has rate $a$ and the other two patches have rate $b\le a$.
\begin{itemize}
\item[$\Sa$] $p_k=k$. The patch $p_k$ is isolated, and the other two exchange individuals at rate $m$ in both directions.
\item[$\Sb$] $(p_1,p_2,p_3)=(1,3,2)$, with one-way dispersal at rate $m$ out of $p_k$: $1\to2$, $3\to1$, $2\to3$.
\item[$\Sc$] $(p_1,p_2,p_3)=(1,2,3)$, with one-way dispersal at rate $m$ out of $p_k$: $1\to2$, $2\to3$, $3\to1$.
\end{itemize}
The two-patch systems have two seasons of equal length. Patch 1 has rates $a_1,b_2$ and patch 2 has rates $b_1,a_2$ in seasons 1 and 2, with $a_i>b_i$. So patch $k$ is the better one in season $k$.
\begin{itemize}
\item[$\Pa$] One-way dispersal at rate $m$ out of the patch with rate $a_k$ in season $k$.
\item[$\Pbb$] One-way dispersal at rate $m$ into the patch with rate $a_k$ in season $k$.
\end{itemize}
These are the systems (38), (39), (41), (33) and (37) of \cite{bl}. We write
\[
\chi=\tfrac12(a_1+a_2),\quad\bar\sigma=\tfrac12(b_1+b_2),\quad\bar r_1=\tfrac12(a_1+b_2),\quad\bar r_2=\tfrac12(b_1+a_2),\quad D_i=a_i-b_i .
\]

\paragraph{Max-plus notation.} For matrices with entries in $\R\cup\{-\infty\}$ let $(X\otimes Y)(j,i)=\max_l[X(j,l)+Y(l,i)]$. The maximal cycle mean $\mu(V)$ is the largest value of $\frac1\ell\sum_{q=1}^\ell V(i_q,i_{q-1})$ over closed walks $i_0,i_1,\dots,i_\ell=i_0$. It is attained
on an elementary cycle.

\begin{lemma}\label{lem:rho}
\begin{enumerate}
\item[(i)] If $\mu(V)>-\infty$ and $v_{\max}$ is the largest entry of $V$, then $V^{\otimes N}(j,i)\le N\mu(V)+(n-1)(v_{\max}-\mu(V))$.
\item[(ii)] For a nonnegative $n\times n$ matrix $P$ let $\gamma(P)$ be the largest geometric mean of entries along a cycle. Then $\gamma(P)\le\rho(P)\le n\gamma(P)$.
\end{enumerate}
\end{lemma}

\begin{proof}
A walk of length $N$ splits into elementary cycles and an elementary path of length $p\le n-1$. The cycles contribute at most $(N-p)\mu(V)$ and the path at most $pv_{\max}$, and $v_{\max}\ge\mu(V)$. This is (i). For (ii), if a cycle of length $\ell$ through $i$ has product $\pi$, then
$P^\ell(i,i)\ge\pi$, so $\rho(P)^\ell\ge\pi$. For the upper bound, if $\gamma(P)=0$, then $P$ is nilpotent. Otherwise $P^N(j,i)$ is a sum of at most $n^{N-1}$ products along walks, each at most a constant times $\gamma(P)^N$ by the same decomposition. Take $N$-th roots.
\end{proof}

For a matrix $M$ with nonnegative entries off the diagonal, $e^{tM}=e^{-ct}\sum_kt^k(M+cI)^k/k!$ with $M+cI\ge0$. Hence for $t>0$ the entry $e^{tM}(j,i)$ is positive if and only if $i\To j$, and it depends only on the entries of $M$ with indices in $\{l:i\To l\To j\}$.

\section{A bound for all dispersal rates and periods}

A line of descent that is in patch $i$ at the start of season $k$ and in patch $j$ at its end has visited only patches $l$ with $i\To l\To j$. Let
\[
U_k(j,i)=\sigma_k\max\{r_{k,l}:i\To l\To j\text{ in season }k\}\quad(-\infty\text{ if not }i\To j),\qquad U=U_K\otimes\cdots\otimes U_1 .
\]

\begin{theorem}\label{thm:A}
$\Lambda(m,T)\le\mu(U)$ for all $m>0$ and $T>0$.
\end{theorem}

\begin{proof}
We first show that for $s\ge0$ and each season
\begin{equation}\label{eq:FK}
e^{sA_k}(j,i)\le e^{sU_k(j,i)/\sigma_k}\,e^{smL_k}(j,i) .
\end{equation}
By the Lie--Trotter formula $e^{sA_k}=\lim_N(e^{sR_k/N}P_N)^N$ with $P_N=e^{smL_k/N}\ge0$. The entry $(j,i)$ of the $N$-th power is the sum over $l_0=i,l_1,\dots,l_N=j$ of $\prod_qe^{sr_{k,l_q}/N}P_N(l_q,l_{q-1})$. A term is nonzero only if $l_{q-1}\To l_q$ for all $q$. Then $i\To l_q\To j$, and the
product of the exponentials is at most $e^{sU_k(j,i)/\sigma_k}$. The remaining sum is $P_N^N(j,i)=e^{smL_k}(j,i)$.

Let $S=e^{\sigma_KTmL_K}\cdots e^{\sigma_1TmL_1}$, which is nonnegative with column sums one. Expand $\Phi(T)^N(j,i)$ over the patches at the season boundaries and apply \eqref{eq:FK} to each factor. The exponents add up to at most $T\,U^{\otimes N}(j,i)$, so $\Phi(T)^N(j,i)\le e^{TU^{\otimes N}(j,i)}S^N(j,i)$. Summing over $j$ and
using Lemma~\ref{lem:rho}(i), where $\mu(U)>-\infty$ since $U(i,i)>-\infty$,
\[
\rho(\Phi(T))^N\le\max_i\sum_j\Phi(T)^N(j,i)\le\exp\big(T[N\mu(U)+(n-1)(u_{\max}-\mu(U))]\big).
\]
Take logarithms, divide by $NT$ and let $N\to\infty$.
\end{proof}

\begin{corollary}\label{cor:A}
For system $\Sa$, $\Lambda(m,T)\le(a+b)/2$ for all $m,T>0$, and $\sup_{m,T}\Lambda=(a+b)/2$. If $a+2b<0$, so that every patch is a sink on average, then dispersal-induced growth occurs if and only if $a+b>0$.
\end{corollary}

Figure~\ref{fig}a shows the growth rate and the bound for one choice of $a$ and $b$.

\begin{proof}
A closed walk for $U$ of length $\ell$ is a closed sequence of $3\ell$ season steps. A step in season $k$ has weight $a/3$ only if it stays in patch $k$. The next season is $k'\ne k$ and starts in patch $k\neq k'$, so its weight is $b/3$. Hence no two cyclically consecutive steps have weight $a/3$. At
most $3\ell/2$ steps have it, and the mean per period is at most $(a+b)/2$. The value is approached as $T\to\infty$ by Corollary~\ref{cor:B}(a).
\end{proof}

\section{Long periods}

For a season matrix $A_k$ and a class $C$ let $\lambda(A_{k,C})$ be the largest real eigenvalue of the principal submatrix on $C$, and put
\[
W_k(j,i)=\sigma_k\max\{\lambda(A_{k,C}):i\To C\To j\}\quad(-\infty\text{ if not }i\To j),\qquad V=W_K\otimes\cdots\otimes W_1 .
\]

\begin{lemma}\label{lem:exp}
For each $k$ there are constants $0<c\le C$ such that for $s\ge3$ and $i\To j$, with $w=W_k(j,i)/\sigma_k$,
\[
c\,e^{sw}\le e^{sA_k}(j,i)\le C(1+s)^{n-1}e^{sw} .
\]
\end{lemma}

\begin{proof}
The entry depends only on the submatrix on $S=\{l:i\To l\To j\}$, which is a union of classes. This submatrix is block triangular, and the largest real part of its eigenvalues is $w$. The Jordan form gives the upper bound. For the lower bound let $C^*\subset S$ be a class with $\lambda(A_{k,C^*})=w$ and $p\in C^*$. Then
\[
e^{sA_k}(j,i)\ge e^{A_k}(j,p)\,e^{(s-2)A_k}(p,p)\,e^{A_k}(p,i),
\]
and the outer factors are positive. Moreover $e^{tA_k}(p,p)\ge e^{tA_{k,C^*}}(p,p)$. If $C^*=\{p\}$, this is $e^{tw}$. Otherwise $A_{k,C^*}$ is irreducible, and the spectral projection onto its Perron eigenvector is positive, so $e^{tA_{k,C^*}}(p,p)\ge c'e^{tw}$ for $t\ge1$, with $c'>0$.
\end{proof}

\begin{theorem}\label{thm:B}
For every $m>0$ there is a constant $C$ such that $|\Lambda(m,T)-\mu(V)|\le C(\log T)/T$ for large $T$.
\end{theorem}

\begin{proof}
$\Phi(T)(j,i)$ is a sum of at most $n^{K-1}$ products of nonnegative entries of the season exponentials. By Lemma~\ref{lem:exp} it vanishes if $V(j,i)=-\infty$ and otherwise satisfies
\begin{equation}\label{eq:phi}
c\,e^{TV(j,i)}\le\Phi(T)(j,i)\le C(1+T)^{K(n-1)}e^{TV(j,i)} .
\end{equation}
The geometric mean of the entries of $\Phi(T)$ along a cycle is then $e^{T\omega}$ up to a factor between $c$ and $C(1+T)^{K(n-1)}$, where $\omega$ is the mean of $V$ along the cycle. So $\frac1T\log\gamma(\Phi(T))=\mu(V)+O((\log T)/T)$, and Lemma~\ref{lem:rho}(ii) changes this by at most $(\log n)/T$.
\end{proof}

\begin{corollary}\label{cor:B}
For every $m>0$, as $T\to\infty$:
\begin{enumerate}
\item[(a)] for $\Sa$, $\Lambda(m,T)\to(a+b)/2$;
\item[(b)] for $\Sb$, $\Lambda(m,T)\to\max\{(a+b-m)/2,\,b\}$;
\item[(c)] for $\Sc$, $\Lambda(m,T)\to\max\{a-m,\,b\}$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) The classes in season $k$ are $\{k\}$ with eigenvalue $a$ and the other two patches with largest eigenvalue $b$. So $W_k=U_k$ and $\mu(V)\le(a+b)/2$ by the proof of Corollary~\ref{cor:A}. The route that starts in patch 1, is in patches $1,3,3,2,2,1$ at the ends of the next six seasons, and so closes after two periods, collects
$a,b,a,b,a,b$.

(b) Let $d=a-m$ and $c=\max\{d,b\}$. All classes are single patches. In each season a line of descent that stays in $p_k$ collects $d$, one that leaves it collects $c$, and one that stays elsewhere collects $b$. Composition gives
\begin{gather*}
3V(1,1)=3V(2,2)=3V(3,3)=d+2b,\quad3V(2,1)=c+b+d,\quad3V(3,1)=2c+b,\\
3V(3,2)=3V(1,3)=c+2b,\quad V(1,2)=V(2,3)=-\infty .
\end{gather*}
The elementary cycles are the loops with mean $(d+2b)/3$, the cycle $1\to3\to1$ with mean $(c+b)/2$ and the cycle $1\to2\to3\to1$ with mean $(3c+5b+d)/9$. As $d\le c$ and $b\le c$, the second is the largest.

(c) Every season weight is at most $c/3$, and the route $1\to2\to3\to1$ collects $c$ in each season.
\end{proof}

For $\Sb$ the limit $(a+b-m)/2$ was conjectured in \cite{bl}. By (b) it holds exactly for $m\le a-b$, and for larger $m$ the limit is $b$. For $\Sc$ the limit $b$ was conjectured for $m\ge a-b$, in agreement with (c).

\section{Fast dispersal}

\begin{theorem}\label{thm:C}
Suppose that in each season $k$ dispersal goes only from a set $D_k$ of patches to patches outside $D_k$: for $i\in D_k$, $L_k(j,i)=\ell_{k,ji}\ge0$ for $j\notin D_k$ and $L_k(i,i)=-\ell_{k,i}$ with $\ell_{k,i}=\sum_j\ell_{k,ji}>0$, and all other entries are zero. Let $Q_k(j,i)=\ell_{k,ji}/\ell_{k,i}$ for $i\in D_k$,
$j\notin D_k$, $Q_k(j,j)=1$ for $j\notin D_k$, and $Q_k=0$ elsewhere. Then for every $T>0$
\[
\lim_{m\to\infty}\Lambda(m,T)=\frac1T\log\rho\Big(\diag(e^{\sigma_KTr_{K,j}})Q_K\cdots\diag(e^{\sigma_1Tr_{1,j}})Q_1\Big).
\]
If all patches outside $D_k$ have rate $b$ in every season $k$, the limit is $b$. In particular it is $b$ for $\Sb$ and $\Sc$ and every $T$.
\end{theorem}

\begin{proof}
Fix a season, drop $k$, and let $t=\sigma T$. The diagonal entries of $e^{tA}$ are $e^{(r_i-m\ell_i)t}\to0$ for $i\in D$ and $e^{r_jt}$ for $j\notin D$. For $i\in D$ and $j\notin D$
\[
e^{tA}(j,i)=m\ell_{ji}\int_0^te^{r_j(t-s)}e^{(r_i-m\ell_i)s}\dd s\;\longrightarrow\;\frac{\ell_{ji}}{\ell_i}\,e^{r_jt} .
\]
All other entries vanish, so $e^{tA}\to\diag(e^{tr_j})Q$, and the spectral radius is continuous. In the special case each factor is $e^{b\sigma_kT}Q_k$, since the rows of $Q_k$ in $D_k$ are zero, and a product of matrices with nonnegative entries and column sums one has spectral radius one.
\end{proof}

The limit $b$ for $\Sb$ and $\Sc$ was conjectured in \cite{bl}.

\section{The critical curve}\label{sec:crit}

The critical curve is the set of pairs $(m,T)$ with $\Lambda(m,T)=0$. Its asymptotics near $m=0$, near the zero $m^*$ of the long-period limit and for $m\to\infty$ were stated as open in \cite{bl} for two-patch systems.

\subsection{Near the origin: exponentially small dispersal}

Let $d_k(i,l)$ be the smallest number of edges on a path from $i$ to $l$ in season $k$. For $\kappa\ge0$ let
\[
V^\kappa_k(j,i)=\max_{l:\,i\To l\To j}\big[\sigma_kr_{k,l}-\kappa\,(d_k(i,l)+d_k(l,j))\big],\qquad V^\kappa=V^\kappa_K\otimes\cdots\otimes V^\kappa_1,\qquad\mu(\kappa)=\mu(V^\kappa),
\]
with $V_k^\kappa(j,i)=-\infty$ if not $i\To j$. A line of descent pays $\kappa$ for each dispersal step and spends the season in the best patch on its way. For $\kappa=0$ this is $U$.

\begin{lemma}\label{lem:dyson}
There are constants $0<c\le C$ and $T_0$ that depend only on the $R_k$, $L_k$ and $\sigma_k$, such that for $T\ge T_0$, $0<m\le1/T$, $\kappa=-(\log m)/T$ and $i\To j$ in season $k$
\[
c\,e^{TV^\kappa_k(j,i)}\le e^{\sigma_kTA_k}(j,i)\le C(1+T)^{2n-2}e^{TV^\kappa_k(j,i)} .
\]
\end{lemma}

\begin{proof}
Drop $k$ and let $s=\sigma T$. Let $N$ be the part of $L$ off the diagonal and $\delta_l=r_l+mL(l,l)$. The Dyson series is
\[
e^{sA}(j,i)=\sum_{J\ge0}m^J\sum_{i=l_0\to\dots\to l_J=j}\ \prod_{q=1}^JN(l_q,l_{q-1})\int_{s_0+\dots+s_J=s}\ \prod_{q=0}^Je^{\delta_{l_q}s_q}\dd s ,
\]
with nonnegative terms, and the domain of integration has volume $s^J/J!$. Let $\nu$ be the largest column sum of $N$.

\emph{Upper bound.} For a walk with $J$ steps and best rate $r^*=r_{l^*}$ the integrand is at most $e^{sr^*}$, since $L(l,l)\le0$, and $m^Je^{sr^*}=e^{T(\sigma r^*-\kappa J)}$. As $d(i,l^*)+d(l^*,j)\le\min\{J,2n-2\}$, this is at most $e^{TV^\kappa(j,i)}m^{(J-2n+2)_+}$. The weights $\prod N$ of the walks with $J$ steps add up to
at most $\nu^J$. With $ms\le1$,
\[
e^{sA}(j,i)\le e^{TV^\kappa(j,i)}\Big[\sum_{J\le2n-2}\frac{(s\nu)^J}{J!}+(s\nu)^{2n-2}\sum_{J>2n-2}\frac{\nu^{J-2n+2}}{J!}\Big]\le C(1+T)^{2n-2}e^{TV^\kappa(j,i)} .
\]
\emph{Lower bound.} Take a walk with $J\le2n-2$ steps that attains $V^\kappa(j,i)$, with best patch at position $p$. Keep only its term and the part of the domain where $s_q\le1$ for $q\ne p$, which has volume one for $s\ge2n-2$. There the integrand is at least $c'e^{sr^*}$ with $c'>0$ that depends on $n$, the rates and $L$ only.
\end{proof}

\begin{theorem}\label{thm:D}
\begin{enumerate}
\item[(a)] There are $C$ and $T_0$ with $|\Lambda(m,T)-\mu(\kappa)|\le C(1+\log T)/T$ for all $T\ge T_0$ and $0<m\le1/T$, where $\kappa=-(\log m)/T$.
\item[(b)] The function $\mu$ is convex, piecewise linear and nonincreasing, $\mu(0)=\mu(U)$, and $\mu(\kappa)=\max_i\sum_k\sigma_kr_{k,i}$ for large $\kappa$.
\item[(c)] Suppose that every patch is a sink on average, $\sum_k\sigma_kr_{k,i}<0$, and that $\mu(U)>0$. Then $\mu$ has exactly one zero $\kappa^*>0$. There is $m_0>0$ such that for large $T$ the function $\Lambda(\cdot,T)$ has a zero in $(0,m_0]$, and all its zeros $m_c(T)$ there satisfy
\[
\frac1T\log m_c(T)\to-\kappa^* ,\qquad\kappa^*=\max_c\frac{G_c}{J_c},
\]
where the maximum is over closed routes $c$ with at least one dispersal step, $G_c$ is the total of $\sigma_kr_{k,l}$ over the best patches $l$ of its seasons, and $J_c$ is its number of dispersal steps.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) follows from Lemma~\ref{lem:dyson} as Theorem~\ref{thm:B} from Lemma~\ref{lem:exp}, with constants that do not depend on $\kappa$. (b) Each entry of $V^\kappa_k$ is a maximum of finitely many functions $g-\kappa J$ with integers $J\ge0$, and so are the entries of $V^\kappa$. The elementary cycle means are maxima of affine functions
with slopes $\le0$. Slope zero means no dispersal step, so the route stays in one patch $i$ and has mean $\sum_k\sigma_kr_{k,i}$. (c) By (b), $\mu(0)>0$ and $\mu<0$ for large $\kappa$. A convex nonincreasing function of this kind has exactly one zero $\kappa^*$, with $\mu>0$ before and $\mu<0$ after it. For $\epsilon>0$ and large $T$, (a) gives
$\Lambda<0$ for $m\le e^{-(\kappa^*+\epsilon)T}$ and $\Lambda>0$ for $e^{-(\kappa^*-\epsilon)T}\le m\le1/T$.

Now let $1/T\le m\le1$, and let $\ell$ be the largest $|L_k(l,l)|$. Take a walk with $J\le2n-2$ steps that attains $U_k(j,i)$, with best patch $l^*$, and keep the same part of the Dyson series as in the lower bound of Lemma~\ref{lem:dyson}. There the exponent is at least
$\sigma_kT(r_{k,l^*}-m\ell)$ up to a constant, and $m^J\ge T^{-(2n-2)}$. So $e^{\sigma_kTA_k}(j,i)\ge c\,T^{-(2n-2)}e^{T(U_k(j,i)-\sigma_km\ell)}$. Multiplying over the seasons, $\Phi(T)(j,i)\ge c^KT^{-K(2n-2)}e^{T(U(j,i)-m\ell)}$, and Lemma~\ref{lem:rho}(ii) gives
\[
\Lambda(m,T)\ge\mu(U)-m\ell-C\,\frac{1+\log T}T .
\]
This is positive for large $T$ and $1/T\le m\le m_0$ if $m_0\le1$ and $m_0\ell\le\mu(U)/2$. So all zeros in $(0,m_0]$ lie in $(0,1/T]$.

Finally, $\mu(\kappa)\le0$ if and only if $G_c\le\kappa J_c$ for all closed routes $c$. Routes with $J_c=0$ satisfy this, and the smallest $\kappa$ for the others is the stated maximum.
\end{proof}

\begin{proposition}\label{prop:kappa}
Assume that every patch is a sink on average and $\mu(U)>0$. Then $\kappa^*$ has the following values.
\begin{center}
\begin{tabular}{llll}
\toprule
System & $\mu(\kappa)$ & Condition & $\kappa^*$\\
\midrule
$\Pa$, $\Pbb$ & $\max\{\bar r_1,\bar r_2,\chi-2\kappa\}$ & $\bar r_1,\bar r_2<0<\chi$ & $(a_1+a_2)/4$\\
$\Sa$, $\Sb$ & $\max\{(a+2b)/3,\,(a+b)/2-3\kappa/2\}$ & $a+2b<0<a+b$ & $(a+b)/3$\\
$\Sc$ & $\max\{(a+2b)/3,\,a-3\kappa\}$ & $a+2b<0<a$ & $a/3$\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}

Figure~\ref{fig}b compares these values with computed critical dispersal rates.

\begin{proof}
$\Pbb$: the finite entries are $V_1^\kappa(1,1)=\frac{a_1}2$, $V^\kappa_1(2,2)=\frac{b_1}2$, $V^\kappa_1(1,2)=\frac{a_1}2-\kappa$, $V^\kappa_2(1,1)=\frac{b_2}2$, $V^\kappa_2(2,2)=\frac{a_2}2$ and $V^\kappa_2(2,1)=\frac{a_2}2-\kappa$. So $V^\kappa(1,1)=\bar r_1$, $V^\kappa(2,2)=\max\{\bar r_2,\chi-2\kappa\}$, $V^\kappa(2,1)=\chi-\kappa$ and
$V^\kappa(1,2)=\bar r_1-\kappa$. The mean of the cycle of length two is the average of $\chi-2\kappa$ and $\bar r_1$. $\Pa$: the finite entries are $V_1^\kappa(1,1)=\frac{a_1}2$, $V_1^\kappa(2,2)=\frac{b_1}2$, $V_1^\kappa(2,1)=\frac{a_1}2-\kappa$, and $V_2^\kappa(1,1)=\frac{b_2}2$, $V_2^\kappa(2,2)=\frac{a_2}2$,
$V_2^\kappa(1,2)=\frac{a_2}2-\kappa$. So $V^\kappa(1,1)=\max\{\bar r_1,\chi-2\kappa\}$, $V^\kappa(2,2)=\bar r_2$, $V^\kappa(2,1)=\chi-\kappa$ and $V^\kappa(1,2)=\bar r_2-\kappa$, and the same argument applies.

$\Sc$: let $\varphi$ be the patch minus $p_k$ modulo 3 at the start of season $k$. A season has weight $a/3$ if and only if $\varphi=0$, and a dispersal step is possible only then. After such a step $\varphi$ is again 0, and without one $\varphi$ runs through $0,2,1,0$. If a closed route over $\ell$ periods has $J$ dispersal steps and stays $Z$ times in the patch with rate $a$, then
$3\ell=J+3Z$, and there are $J+Z=\ell+2J/3$ seasons with rate $a$. The mean is $\frac{a+2b}3+\frac J\ell\big(\frac{2(a-b)}9-\kappa\big)$ with $0\le J/\ell\le3$, and both ends are attained.

$\Sb$: here $\varphi$ runs through $0,1,2,0$ without a dispersal step and $0,2,0$ with one. So $3\ell=3Z+2J$, there are $\ell+J/3$ seasons with rate $a$, and the mean is $\frac{a+2b}3+\frac J\ell\big(\frac{a-b}9-\kappa\big)$ with $0\le J/\ell\le\frac32$, both ends attained.

$\Sa$: two cyclically consecutive seasons with weight $a/3$ of a route are at least three seasons apart if they are of the same type. If they are of different types, they are at least two seasons apart with a dispersal step between them. So $3\ell\ge3N_a-J$ for the number $N_a$ of these seasons, and $N_a\le3\ell/2$ by the proof of Corollary~\ref{cor:A}. The mean
is at most $\frac{a+2b}3+\min\{\frac J\ell,\frac32\}\frac{a-b}9-\kappa\frac J\ell$, whose maximum over $J/\ell\ge0$ is the stated value. It is attained by staying in one patch and by the route of Corollary~\ref{cor:B}(a), which has three dispersal steps in two periods.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{groupplot}[group style={group size=2 by 1, horizontal sep=1.8cm}, width=0.455\linewidth, height=0.38\linewidth,
  tick label style={font=\footnotesize}, label style={font=\footnotesize}, title style={font=\footnotesize, at={(0,1.02)}, anchor=south west},
  legend style={font=\scriptsize, draw=none, fill=none}, legend cell align=left, xmode=log]
\nextgroupplot[title={\textbf{a}}, xlabel={period $T$}, ylabel={$\Lambda(m,T)$}, xmin=1, xmax=3000, ymin=-0.22, ymax=0.13, legend pos=south east,
  scaled y ticks=false, yticklabel style={/pgf/number format/fixed}]
\addplot[black, dashed, forget plot, domain=1:3000, samples=2]{0.1};
\addplot[blue!70!black, thick] table[x=T,y=large]{data/periods.csv.tex};
\addplot[orange!85!black, thick, densely dashed] table[x=T,y=mid]{data/periods.csv.tex};
\addplot[green!45!black, thick, densely dotted] table[x=T,y=small]{data/periods.csv.tex};
\legend{$m=1$, $m=0.05$, $m=0.001$}
\nextgroupplot[title={\textbf{b}}, xlabel={period $T$}, ylabel={$-\frac1T\log m_c(T)$}, xmin=80, xmax=13000, ymin=0, ymax=0.4, legend style={at={(1.03,0.5)}, anchor=west}]
\addplot[only marks, mark=*, mark size=1.6pt, black] coordinates {(100,0.32865)(300,0.33177)(1000,0.33286)(3000,0.33318)(10000,0.33329)};
\addplot[only marks, mark=square*, mark size=1.5pt, blue!70!black] coordinates {(100,0.24451)(300,0.24817)(1000,0.24945)(3000,0.24982)(10000,0.24995)};
\addplot[only marks, mark=triangle*, mark size=2pt, orange!85!black] coordinates {(100,0.12865)(300,0.13177)(1000,0.13286)(3000,0.13318)(10000,0.13329)};
\addplot[only marks, mark=diamond*, mark size=2pt, green!45!black] coordinates {(100,0.10172)(300,0.08202)(1000,0.07248)(3000,0.06897)(10000,0.06748)};
\addplot[black, thin, domain=80:13000, samples=2]{1/3};
\addplot[blue!70!black, thin, domain=80:13000, samples=2]{0.25};
\addplot[orange!85!black, thin, domain=80:13000, samples=2]{2/15};
\addplot[green!45!black, thin, domain=80:13000, samples=2]{1/15};
\legend{$\Sc$,$\Pbb$,$\Sb$,$\Sa$}
\end{groupplot}
\end{tikzpicture}
\caption{\textbf{a}~Growth rate of system $\Sa$ with $a=1$, $b=-0.8$ against the bound $(a+b)/2=0.1$ (dashed line). \textbf{b}~Critical dispersal rate for long periods. Markers: computed. Lines: $\kappa^*$ of Proposition~\ref{prop:kappa}. Parameters: $a=1$ with $b=-0.8$ for
$\Sa$ and $b=-0.6$ for $\Sb$ and $\Sc$, and $(a_1,b_1,a_2,b_2)=(\frac12,-1,\frac12,-\frac32)$ for $\Pbb$.}
\label{fig}
\end{figure}

\subsection{Near the zero of the long-period limit}

Now consider $A_k=R_k+mL_k$ as a function of $m$, and let $\lambda_k$ be the largest real eigenvalue of $A_k$. Suppose it is simple, with right and left eigenvectors $v_k,u_k\ge0$, $u_k^\top v_k=1$. Indices are cyclic, $u_{K+1}=u_1$.

\begin{theorem}\label{thm:E}
\begin{enumerate}
\item[(a)] Let all $\lambda_k$ be simple and $p=\prod_ku_{k+1}^\top v_k>0$. Then there is $\delta>0$ with
\[
\Lambda(m,T)=\bar\lambda+\frac{c_1}T+O\Big(\frac{e^{-\delta T}}T\Big),\qquad\bar\lambda=\sum_k\sigma_k\lambda_k,\quad c_1=\log p ,
\]
uniformly on compact sets of $m$ on which the assumptions hold.
\item[(b)] Let the assumptions hold near $m^*$, let $\bar\lambda(m^*)=0$, let $\bar\lambda$ be differentiable at $m^*$ with $\bar\lambda'(m^*)\neq0$, and $c_1(m^*)\ne0$. Put $C=-c_1(m^*)/\bar\lambda'(m^*)$. Then there is $T_0$ such that for $m$ close to $m^*$ the function $\Lambda(m,\cdot)$ has a zero in $[T_0,\infty)$ if $(m-m^*)C>0$, and none
if $(m-m^*)C<0$. All such zeros $T_c(m)$ satisfy $T_c(m)\,(m-m^*)\to C$ as $m\to m^*$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) For a matrix with nonnegative entries off the diagonal every other eigenvalue has real part smaller than $\lambda_k$. So $e^{sA_k}=e^{s\lambda_k}(v_ku_k^\top+O(e^{-\delta's}))$ with some $\delta'>0$, and
\[
\Phi(T)=e^{T\bar\lambda}\Big(\prod_{k<K}(u_{k+1}^\top v_k)\,v_Ku_1^\top+O(e^{-\delta T})\Big).
\]
The matrix of rank one has the simple eigenvalue $p$ and otherwise the eigenvalue zero. A simple eigenvalue depends smoothly on the matrix, so $\rho(\Phi(T))=e^{T\bar\lambda}(p+O(e^{-\delta T}))$. On compact sets of $m$ the spectral gaps are bounded below and the projections $v_ku_k^\top$ are continuous, so the constants are uniform.

(b) We have $T\Lambda(m,T)=T\bar\lambda(m)+c_1(m)+\varepsilon$ with $|\varepsilon|\le C'e^{-\delta T}$. Choose $T_0$ with $C'e^{-\delta T_0}<|c_1(m^*)|/4$, and then $m$ so close to $m^*$ that $|c_1(m)-c_1(m^*)|$ and $T_0|\bar\lambda(m)|$ are below $|c_1(m^*)|/4$. If $\bar\lambda(m)$ and $c_1(m^*)$ have the same sign, which is the case $(m-m^*)C<0$, there is no zero. Otherwise
$T\Lambda$ has the sign of $c_1(m^*)$ at $T_0$ and the opposite sign for large $T$. At a zero, $T_c=-(c_1(m)+\varepsilon)/\bar\lambda(m)$, and $T_c\to\infty$ as $m\to m^*$. This gives the limit.
\end{proof}

\begin{corollary}\label{cor:E}
For system $\Pa$ with $0<\chi<\min\{D_1,D_2\}$ the long-period limit is $\chi-m$ near $m^*=\chi$, and
\[
T_c(m)\,(m-\chi)\to\log g,\qquad g=\frac{\chi^2}{(D_1-\chi)(D_2-\chi)} ,
\]
if $g\ne1$. For $(a_1,b_1,a_2,b_2)=(1,-\frac12,\frac32,-\frac12)$ this is $T_c(m)\approx\log(25/3)/(m-\frac54)$ for $m\downarrow\frac54$. For $(\frac12,-1,\frac12,-\frac32)$ it is $T_c(m)\approx\log6/(\frac12-m)$ for $m\uparrow\frac12$.
\end{corollary}

\begin{proof}
For $m<\min\{D_1,D_2\}$ the matrices are triangular with $\lambda_1=a_1-m$ and $\lambda_2=a_2-m$, both simple. The eigenvectors are $v_1=(1,\frac m{D_1-m})$, $u_1=(1,0)$, $v_2=(\frac m{D_2-m},1)$, $u_2=(0,1)$. So $\bar\lambda=\chi-m$ and $c_1=\log\frac{m^2}{(D_1-m)(D_2-m)}$. Apply Theorem~\ref{thm:E}(b) with $\bar\lambda'=-1$.
\end{proof}

The two parameter sets are those of Figures 5 and 3 of \cite{bl}.

\subsection{Fast dispersal and short periods}

\begin{theorem}\label{thm:F}
Fix $s>0$ and suppose that $1$ is a simple eigenvalue of $P(s)=e^{\sigma_KsL_K}\cdots e^{\sigma_1sL_1}$, with right eigenvector $\pi_1$ with entries of sum one. Let $\pi_{k+1}=e^{\sigma_ksL_k}\pi_k$. Then
\[
\lim_{T\to0}\Lambda(s/T,T)=c(s):=\sum_k\sigma_k\int_0^1r_k^\top e^{u\sigma_ksL_k}\pi_k\dd u .
\]
If $1$ is a simple eigenvalue of $P(s)$ for all $s$ in a compact subset of $(0,\infty)$, the limit is uniform there.
\end{theorem}

\begin{proof}
For $m=s/T$ we have $\Phi=F(s,T)=\prod_ke^{\sigma_k(sL_k+TR_k)}$, which is analytic in $(s,T)$ with $F(s,0)=P(s)$. The matrix $P(s)$ is nonnegative with column sums one and a positive diagonal, so its other eigenvalues have modulus less than one. The eigenvalue of $F$ near one is $\rho(\Phi)$ for small $T$, and its derivative at $T=0$ is $\one^\top\partial_TF(s,0)\pi_1$. Since
$\partial_Te^{\sigma(sL+TR)}|_{T=0}=\sigma\int_0^1e^{(1-u)\sigma sL}Re^{u\sigma sL}\dd u$ and $\one^\top e^{tL}=\one^\top$, the derivative is $c(s)$. The eigenvalue is analytic in $(s,T)$ near $T=0$, so the convergence is uniform on compact sets.
\end{proof}

\begin{corollary}\label{cor:F}
Let $\theta(s)=\tanh(s/4)/(s/2)$, which decreases from $\frac12$ to $0$. Then
\[
c(s)=\bar\sigma+(\chi-\bar\sigma)\,\theta(s)\ \text{ for }\Pa,\qquad c(s)=\chi-(\chi-\bar\sigma)\,\theta(s)\ \text{ for }\Pbb .
\]
If $c$ has a zero $s^*>0$, then for small $T$ there is a zero $m_c(T)$ of $\Lambda(\cdot,T)$ with $T\,m_c(T)\to s^*$, and this holds for all zeros with $Tm_c(T)$ in a fixed compact subset of $(0,\infty)$. The number $s^*$ is given by $\frac{\tanh(s^*/4)}{s^*/4}=\frac{-2\bar\sigma}{\chi-\bar\sigma}$ for $\Pa$, if $\bar\sigma<0<\chi+\bar\sigma$, and by $\frac{\tanh(s^*/4)}{s^*/4}=\frac{2\chi}{\chi-\bar\sigma}$
for $\Pbb$, if $\chi+\bar\sigma<0<\chi$.
\end{corollary}

\begin{proof}
Let $e=e^{-s/2}$. In both systems all entries of $P(s)$ are positive, and at the start of each season the patch from which individuals leave holds the mass $1/(1+e)$. For $\Pa$, $P(s)$ has rows $(e+(1-e)^2,\,1-e)$ and $(e(1-e),\,e)$ and fixes $(1,e)/(1+e)$, and after season 1 the mass is distributed as $(e,1)/(1+e)$. $\Pbb$ is the same with the patches exchanged. The mass in the patch
that is left decays at rate $s$, and its mean over the season is $\frac{1-e}{(1+e)s/2}=\theta(s)$. This patch has the rate $a_k$ in $\Pa$ and $b_k$ in $\Pbb$, which gives $c$. As $\theta$ is strictly monotone, $c$ changes sign at $s^*$, and Theorem~\ref{thm:F} on both sides of $s^*$ gives the zero of $\Lambda$. By uniform convergence, zeros with $mT$ in a compact set can only accumulate at a zero of $c$, which is $s^*$.
\end{proof}

For system $\Pa$ with the parameters of Figure 5 of \cite{bl}, $\tanh(y)/y=\frac47$ with $y=s^*/4$ and $s^*=6.4697\ldots$, so in the plane of $m$ and the frequency $1/T$ the critical curve has a branch with $1/T\sim m/s^*$. Zeros with $mT\to0$ or $mT\to\infty$ are not covered.

\section{Scope and checks}\label{sec:checks}

The seasons are piecewise constant. Theorem~\ref{thm:B} is stated for fixed $m$, Theorem~\ref{thm:D}(a) for $m\le1/T$. Theorem~\ref{thm:D}(c) gives the exponent of the critical dispersal rate. Theorem~\ref{thm:E}(b) needs simple eigenvalues in every season, $p>0$, $\bar\lambda'(m^*)\ne0$ and $c_1(m^*)\ne0$. The model is linear, so the results describe the growth
of a small population.

The scripts in \cite{repo} compute $\Lambda$ from products in the logarithmic domain. They confirm the bound of Theorem~\ref{thm:A} and the limits of Theorems~\ref{thm:B}, \ref{thm:C} and~\ref{thm:D} on random systems with two to four patches and seasons, including disconnected networks, and the constants of Corollaries~\ref{cor:E}
and~\ref{cor:F} by root finding.

Theorem~\ref{thm:A} is proved in Lean~4 with Mathlib, with the standard axioms only, and so are $\mu(U)=(a+b)/2$ and the bound $\Lambda(m,T)\le(a+b)/2$ for $\Sa$ in Corollary~\ref{cor:A}. The count of favourable seasons for $\Sc$ in Proposition~\ref{prop:kappa} is also proved there. The other results are proved in this paper only. The files are in the directory \texttt{laif/dispersal-induced-growth} of \cite{repo}.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content. The
scripts and Lean files that check parts of the results are in the repository \cite{repo}.

\end{document}